\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}

\setlist{itemsep=1pt,topsep=3pt}

\newtheorem{theorem}{Theorem}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\Cov}{\operatorname{Cov}}
\title{Randomized Balanced Colourings of Cycles and Tori}
\hypersetup{pdftitle={Randomized Balanced Colourings of Cycles and Tori},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study how evenly a randomized LOCAL algorithm with $T$ rounds can distribute its labels. On a cycle with $n$ vertices we show that, for $T$ up to a constant fraction of $n$, every $T$-round algorithm that 3-colours the cycle with all classes of size $n/3\pm g$ with constant probability has $g=\Omega(\sqrt{n/T})$. This was conjectured in earlier work. The bound holds for algorithms without identifiers or with identifiers from a set of at least $n^2$ elements. It extends to arbitrary labellings, to every target density, and to tori of every fixed dimension $d$, where it is $\Omega(\sqrt{n/T^d})$. On cycles the bound is tight: for $T$ between $C\log^*n$ and $n/C$ there is an $O(T)$-round algorithm that outputs a proper 3-colouring with all classes of size $n/3\pm O(\sqrt{n/T})$ with probability at least $2/3$. The lower bound on cycles is also proved in Lean, with explicit constants.
\end{abstract}

\section{Introduction}

A labelling of an $n$-vertex graph is \emph{$g$-balanced} for a label with target density $\alpha$ if the number of vertices with this label lies in $[\alpha n-g,\alpha n+g]$. In~\cite{eq} it is conjectured that every randomized LOCAL algorithm that 3-colours the cycle $C_n$ in $T\le n/C_0$ rounds, with all classes of size $n/3\pm g$ with probability at least $2/3$, has $g\ge\sqrt{n/T}/C_0$. Theorem~\ref{thm:lower} proves this for algorithms without identifiers, or with identifiers from a set of at least $n^2$ elements. It holds in every fixed dimension and for every target density. Theorem~\ref{thm:upper} shows that the bound is tight on cycles. Theorem~\ref{thm:lean} gives explicit constants on cycles and is proved in Lean.

\paragraph{Model.} In the randomized LOCAL model with $T$ rounds a vertex sees everything within distance $T$. Vertices have private random bits and may have distinct identifiers from a set of at least $n^2$ elements. The numbers $n$ and $T$ are known. The $d$-dimensional torus is $\Z_{N_1}\times\dots\times\Z_{N_d}$ with $n=N_1\cdots N_d$. In Theorem~\ref{thm:lower} the edges may even be oriented consistently and labelled with their axis.

\subsection*{Results}

\begin{theorem}\label{thm:lower}
For every $d\ge1$ and $p\in(0,1]$ there are constants $c,C>0$ such that the following holds. Let $T\ge1$, let all $N_i\ge CT$, let $\alpha\in(0,1)$ and $\eta=\min(\alpha,1-\alpha)$ with $\eta n\ge CT^d$. If a $T$-round randomized algorithm labels the vertices of the torus such that with probability at least $p$ the number of vertices with a given label lies in $[\alpha n-g,\alpha n+g]$, then $g\ge c\sqrt{\eta n/T^d}$.
\end{theorem}

The labelling need not be a proper colouring.

\begin{theorem}\label{thm:upper}
There is a constant $C$ such that for $C\log^*n\le T\le n/C$ there is a randomized $O(T)$-round algorithm that outputs a proper 3-colouring of $C_n$ in which, with probability at least $2/3$, all classes have size $n/3\pm C\sqrt{n/T}$.
\end{theorem}

\begin{theorem}[cycles, explicit constants]\label{thm:lean}
Let $n,T\ge1$ be integers, let $0<\alpha<1$, $p>0$ and $g$ be real, and let $\eta=\min(\alpha,1-\alpha)$. The vertices of $C_n$ have independent uniform symbols from a finite set, and every vertex computes a label $0$ or $1$ from the symbols of the $2T+1$ vertices at distance at most $T$, all by the same rule. If $p^3\eta n\ge41472\,T$ and the number of ones lies in $[\alpha n-g,\alpha n+g]$ with probability at least $p$, then
\[g\ge\frac{p}{288}\sqrt{\frac{p\,\eta n}{2T}}.\]
If the vertices also have uniformly random distinct identifiers from a set of at least $n^2$ elements, which the rule may use, and $p^3\eta n\ge331776\,T$, then $g\ge\frac{p}{576}\sqrt{p\,\eta n/(4T)}$.
\end{theorem}

So, up to a constant factor in $T$, the best imbalance on cycles with constant success probability is $\Theta(\sqrt{n/T})$ for all $T$ between $C\log^*n$ and $n/C$. Order $\log^*n$ rounds are necessary for any proper 3-colouring~\cite{ring}. Table~\ref{tab} compares the bounds with the previous ones, to our knowledge the best.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.9cm}>{\raggedright\arraybackslash}p{5.6cm}>{\raggedright\arraybackslash}p{4.2cm}@{}}
\toprule
Imbalance $g$ with $T$ rounds & Previous best bound & Here\\
\midrule
$C_n$, lower bound & conjectured $\Omega(\sqrt{n/T})$~\cite{eq} & $\Omega(\sqrt{n/T})$\\
\addlinespace
$C_n$, upper bound & $O(\sqrt{(n/T)\log^*n\,\log n})$, with high probability~\cite{eq} & $O(\sqrt{n/T})$, with constant probability\\
\addlinespace
Torus of dimension $d$, lower bound & none & $\Omega(\sqrt{n/T^d})$\\
\bottomrule
\end{tabular}
\caption{Bounds for randomized algorithms and constant target density.}\label{tab}
\end{table}

A related theorem in probability treats one dimension and a fixed window: if the partial sums of a stationary block factor have bounded variance, then each term is, up to a constant, a difference of two consecutive terms of a stationary sequence~\cite{mdep}. Theorem~\ref{thm:lower} is uniform in the window size $T$ and holds in every dimension.

\section{Lower bound}\label{sec:lower}

This section proves Theorem~\ref{thm:lower}.

\paragraph{Reduction to a product space.} Give each vertex an independent symbol: an identifier drawn uniformly from the identifier set, and its random bits. Each of the $n(n-1)/2$ pairs of identifiers coincides with probability at most $1/n^2$, so the identifiers are distinct with probability at least $1/2$. Given this, the algorithm satisfies the balance condition with probability at least $p$. So the algorithm, run on these symbols (with an arbitrary output where a vertex sees two equal identifiers), satisfies the balance condition with probability at least $p'=p/2$. Let $X=(X_v)$ be the symbols. With $Y_v=1$ if $v$ gets the label and $0$ otherwise, $Y_v=F(X\text{ on the cube }v+[-T,T]^d)$ for one fixed function $F$. Let $S=\sum_vY_v$ and $\mu=\E[Y_v]$.

The function $F$ can be applied on every torus with all sides at least $2T+1$. This is used below for small tori.

\paragraph{Boxes.} Let $P=\prod[u_i,v_i)$ be a box of positions with all sides at least $2T$, and $N(P)=\sum_{v\in P}Y_v$. It depends on the symbols in $P^+=\prod[u_i-T,v_i+T)$. Let $P^-=\prod[u_i+T,v_i-T)$ and let the \emph{frame} of $P$ be $P^+\setminus P^-$. Cut each axis of a torus at some coordinates with distances at least $2T$. This splits the torus into boxes. The \emph{slab} of a cut at $u$ on axis $i$ is the set of sites with $i$-th coordinate in $[u-T,u+T)$. The union of the slabs is the \emph{frame set} of the cuts, and every frame of a box is contained in it. The sets $P^-$ of the boxes are disjoint and outside the frame set. So, given the symbols on the frame set, the numbers $N(P)$ of the boxes are independent, and $N(P)$ depends only on the frame of $P$ and on $P^-$.

For a frame content $b$ let $\delta_P(b)=1-\max_k\Pr[N(P)=k\mid\text{frame}=b]$. Its mean $\bar\delta_P=\E[\delta_P]$ depends only on the side lengths, as long as $P^+$ does not wrap around the torus.

Put $m=4(d+1)T$ and $\varepsilon=\eta/(8(d+1)8^d)$. Consider all shapes with side lengths in $[m/2,3m/2]$.

\paragraph{Case 1: some such shape has $\bar\delta\ge\varepsilon$.} Let its sides be $a_1,\dots,a_d$. On axis $i$ make $\floor{N_i/a_i}$ cuts, so that all intervals have length $a_i$ except one of length in $[a_i,2a_i)$. This gives $M\ge c_1n/T^d$ boxes of the chosen shape, where $c_1$ depends only on $d$. Let $\Sigma$ be the sum of $\delta_P(\text{frame})$ over these $M$ boxes. Its mean is at least $M\varepsilon$. The terms lie in $[0,1]$, and each is independent of all but at most $3^d$ of them, counting itself, so the variance is at most $3^d\E[\Sigma]$. By Chebyshev, $\Sigma<M\varepsilon/2$ has probability at most $4\cdot3^d/(M\varepsilon)$, which is at most $p'/2$ if $C$ is large enough, since $M\varepsilon$ is at least a constant times $\eta n/T^d$.

Given the frame set, $S$ is a sum of independent integer variables. By the Kolmogorov-Rogozin inequality~\cite{rog} no value of $S$ has conditional probability above $C_2/\sqrt\Sigma$. The interval $[\alpha n-g,\alpha n+g]$ contains at most $2g+1$ integers. Hence
\[p'\le\frac{p'}2+(2g+1)\,C_2\sqrt{\frac2{M\varepsilon}},\]
so $2g+1\ge c_2\sqrt{\eta n/T^d}$. For $C$ large enough the right side is at least $2$, and $g\ge(c_2/4)\sqrt{\eta n/T^d}$.

\paragraph{Case 2: all such shapes have $\bar\delta<\varepsilon$.} We show that $\mu$ is close to an integer.

\emph{Step 1: the total count on small tori is almost constant.} Let $a=(a_1,\dots,a_d)$ with $m\le a_i\le2m$, and let $N_a$ be the total $\sum_vY_v$ on the torus with sides $a_i$ and independent symbols. For $j=0,\dots,d$ take the two cuts $2Tj$ and $2Tj+m/2$ on every axis. The slabs of the $2(d+1)$ cuts on one axis are disjoint, since $m=2(d+1)\cdot2T$. Let $R_j$ be the frame set for the cuts with index $j$. The boxes have sides in $[m/2,3m/2]$, and their sets $P^+$ do not wrap around, since the other interval on each axis has length at least $m/2\ge2T$. So with probability at least $1-2^d\varepsilon$ every box count is the most likely value for its frame, and then $N_a$ is a function of the symbols on $R_j$. Therefore, if all symbols outside $R_j$ are replaced by fresh independent ones, $N_a$ does not change, except with probability at most $2^{d+1}\varepsilon$. Do this for $j=0,\dots,d$ in turn. A site lies in $R_j$ only if one of its $d$ coordinates is in a slab with index $j$, so each site is outside some $R_j$. At the end all symbols have been replaced, and the new configuration $X'$ is independent of $X$. So
\[\Pr[N_a(X)=N_a(X')]\ge1-\varepsilon_1\qquad\text{with }\varepsilon_1=(d+1)2^{d+1}\varepsilon.\]
For independent copies this probability is $\sum_k\Pr[N_a=k]^2\le\max_k\Pr[N_a=k]$. So there is an integer $\kappa(a)$ with $\Pr[N_a=\kappa(a)]\ge1-\varepsilon_1$. Note that $\varepsilon_1<1/4$.

\emph{Step 2: $\kappa$ is affine in each coordinate.} Fix $a_2,\dots,a_d$. For $a\ge2T$ let a segment of length $a$ be a part $[0,a)$ of the first axis, times the full torus in the other axes. Let $B,B'$ be independent contents of slabs of thickness $2T$ on the first axis. A torus with first side $x\in[m,2m)$ is a segment of length $x-2T$ from $B$ to $B'$ followed by a segment of length $2T$ from $B'$ to $B$. Replace the second segment by one of length $2T+1$ with the same $B,B'$. The result is a torus of first side $x+1$. Both tori have independent symbols. With probability at least $1-2\varepsilon_1$ their totals are $\kappa(x,\dots)$ and $\kappa(x+1,\dots)$, and the first segment cancels in the difference. So $\kappa(x+1,\dots)-\kappa(x,\dots)$ is the value, taken with probability more than $1/2$, of the difference of the two short segments. The law of this difference does not depend on $x$. Hence $\kappa(x+1,\dots)-\kappa(x,\dots)$ is the same for all $x\in[m,2m)$. The same holds for the other axes.

\emph{Step 3: the density.} So $\kappa$ is a polynomial on $[m,2m]^d$ that is affine in each variable. Let $\lambda$ be the coefficient of $a_1\cdots a_d$. It is the alternating sum of $\kappa$ over the corners of a unit cube, so $\lambda$ is an integer. The alternating sum over the corners of $[m,2m]^d$ is $\lambda m^d$. Since $0\le N_a\le a_1\cdots a_d$ and $\E[N_a]=\mu a_1\cdots a_d$, we have $\abs{\kappa(a)-\mu a_1\cdots a_d}\le\varepsilon_1(2m)^d$. The alternating sum of $\mu a_1\cdots a_d$ over the same corners is $\mu m^d$. Therefore
\[\abs{\lambda-\mu}\le2^d\cdot2^d\varepsilon_1=2(d+1)8^d\varepsilon=\eta/4.\]

\emph{Step 4: contradiction.} We may assume $\alpha\le1/2$, otherwise count the vertices without the label. So $\eta=\alpha$. We may also assume $g\le\eta n/8$, since otherwise $g>\eta n/8\ge\sqrt{\eta n/T^d}/8$. The variance of $S$ is at most $n\mu(4T+1)^d$, since $Y_v$ and $Y_w$ are independent if the cubes around $v$ and $w$ are disjoint, and $\Cov(Y_v,Y_w)\le\mu$. With probability at least $p'$ we have $\abs{S-\eta n}\le g$, and by Chebyshev there is an outcome of this kind with $\abs{S-\mu n}\le\sqrt{2n\mu(5T)^d/p'}$. With $z=\mu/\eta$ this gives
\[\abs{z-1}\le\frac18+\sqrt{\frac{2z\,5^dT^d}{p'\eta n}}\le\frac18+\frac{\sqrt z}8\]
for $C$ large enough, so $z$ lies in $[1/2,3/2]$. Then $\mu\ge\eta/2$ and $1-\mu\ge1/4\ge\eta/2$, so $\mu$ has distance at least $\eta/2$ from every integer. This contradicts $\abs{\lambda-\mu}\le\eta/4$. So Case~2 does not occur, and Theorem~\ref{thm:lower} is proved.\qed

\section{Upper bound on cycles}\label{sec:upper}

This section proves Theorem~\ref{thm:upper}. The algorithm picks \emph{connector} vertices with gaps of order $T$, colours the path between two connectors periodically with a random order of the colours, and then colours the connectors.

\paragraph{Connectors.} Every vertex $v$ draws a uniform number $U_v\in[0,1]$. Let $r_i=T/2^i$ for $i=0,\dots,J-1$, where $J$ is the largest number with $r_{J-1}\ge3$. Let $A_i$ be the set of vertices $v$ whose $U_v$ is the largest in distance at most $r_i$ from $v$. Let $A_J$ be a maximal set of vertices with pairwise distance at least $3$, computed in $O(\log^*n)$ rounds~\cite{cv}. If there are no identifiers, the vertices draw random ones with $O(\log n)$ bits for this step, independent of the numbers $U_v$; two of them coincide with probability $O(1/n)$. Put $e_i=9r_i2^i/(i+1)^2=9T/(i+1)^2$ for $i<J$. A vertex $v$ is a connector if for some $i$ we have $v\in A_i$ and there is no vertex of $A_h$ within distance $e_h$ of $v$, for all $h<i$. Let $B$ be the set of connectors.

\begin{itemize}
\item \emph{Distances.} Two connectors have distance at least $3$. If both come from the same $A_i$, this holds since $r_i\ge3$, or by the choice of $A_J$. If they come from $A_h$ and $A_i$ with $h<i$, their distance is more than $e_h=r_h\cdot9\cdot2^h/(h+1)^2\ge r_h\ge3$, since $2^h/(h+1)^2\ge4/9$.
\item \emph{Gaps.} Every vertex $x$ has a connector within distance $2+9T\sum_h1/(h+1)^2\le2+15T$. Start with a vertex of $A_J$ within distance $2$ of $x$. If the current vertex $v\in A_i$ is not a connector, go to a vertex of some $A_h$ with $h<i$ within distance $e_h$ of $v$. The indices decrease, so each $e_h$ is used at most once. The same argument, started at a vertex at distance $17T+2$ from $x$ in either direction, gives a connector on both sides of $x$ within distance $O(T)$.
\item \emph{Number.} $\E\abs B=O(n/T)$. The set $A_i$ has expected size at most $n/r_i$, which covers $i=0$. For $i\ge1$ let $v$ be a vertex and $h=i-1$. If $v\in B$ comes from $A_i$, then no vertex within distance $e_h$ of $v$ is in $A_h$. Split the part of this range at distance more than $2r_h$ from $v$ into disjoint paths with $5\ceil{r_h}$ vertices. If the largest $U$ on such a path is at one of its middle $\ceil{r_h}$ vertices, which has probability $1/5$, this vertex is in $A_h$. These events are independent of each other and of the numbers $U$ within distance $r_i$ of $v$, which decide whether $v\in A_i$. The number of these paths is at least $c2^h/(h+1)^2-2$ for a constant $c>0$. So the probability that $v\in B$ comes from $A_i$ with $i<J$ is at most $(1/r_i)\cdot O(\exp(-c'2^i/(i+1)^2))$, and for $i=J$, where we use only the condition on $A_{J-1}$, it is at most $O(\exp(-c'2^J/(J+1)^2))$. Here $2^J\ge T/6$, so the last term is $O(1/T)$. The sum over $i<J$ is $(1/T)\sum_i2^i\,O(\exp(-c'2^i/(i+1)^2))=O(1/T)$.
\end{itemize}

\paragraph{Colours.} The paths between consecutive connectors are called blocks. Each has at least $2$ and at most $O(T)$ vertices. Each block draws an independent uniform order $(x,y,z)$ of the three colours, and is coloured $x,y,z,x,y,z,\dots$ from its first vertex in a direction fixed by its random bits. Then every connector takes a colour that neither of its two neighbours has: the only one, or a uniformly random one of two. Connectors are not adjacent, so the colouring is proper. All of this takes $O(T)$ rounds.

\paragraph{Balance.} Fix the set $B$. The random choices of the colours are symmetric under permutations of the colours, so each class has expected size exactly $n/3$. Each block has class sizes that differ by at most $1$. If one block changes its order, or one connector its random choice, a class size changes by at most $3$. So by the Efron-Stein inequality the variance of each class size is $O(\abs B)$. The conditional mean given $B$ is $n/3$ for every $B$, so the variance of each class size is $O(\E\abs B)=O(n/T)$. By Chebyshev and a union bound over the three classes, all classes have size $n/3\pm C\sqrt{n/T}$ with probability at least $2/3$.\qed

The same proof gives every constant success probability below $1$, with $C$ depending on it.

\section{Numerical checks}

The script \path{check.py}, in the folder \path{laif/randomized-balanced-colouring/sim} of \url{https://github.com/ssenge/LAIF}, runs the algorithm of Section~\ref{sec:upper} on cycles. It checks that the connectors have distance at least $3$, that the gaps are $O(T)$, that the colouring is proper, and that the number of connectors times $T/n$ and the imbalance divided by $\sqrt{n/T}$ stay bounded. The set $A_J$ is built greedily there. The script also checks the splitting of Section~\ref{sec:lower} on one- and two-dimensional tori: for random rules $F$ and given frames, the box counts add up to the total and do not depend on symbols outside their own set $P^+$. It does not test the lower bound itself.

\section{The lower bound on cycles in Lean}\label{sec:lean}

The folder \path{laif/randomized-balanced-colouring/lean} of the same repository has a formalization in Lean~4 (\path{leanprover/lean4:v4.36.0-rc1}) with Mathlib at revision \path{d875a8de5222}. It proves Theorem~\ref{thm:lean} without further assumptions. The theorems depend only on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Theorem~\ref{thm:lower} in dimension at least $2$ and Theorem~\ref{thm:upper} are not formalized. The symbol set is finite and of any size. An algorithm with infinitely many random bits per vertex agrees with such a rule, except with arbitrarily small probability; this step is not formalized either.

In dimension one the proof is simpler than in Section~\ref{sec:lower}. It needs neither the variance bounds nor the Kolmogorov--Rogozin inequality, as follows.

Let $k=2T$, and let $\mathrm{cnt}(w)$ be the number of ones on the windows of length $k+1$ inside a word $w$. If $|B|=k$, then $\mathrm{cnt}(xBy)=\mathrm{cnt}(xB)+\mathrm{cnt}(By)$. Let $\rho(a)$ be the probability that $\mathrm{cnt}(BIC)\ne\mathrm{cnt}(BJC)$ for independent uniform words $B,C$ of length $k$ and $I,J$ of length $a$. Put $\varepsilon=p\eta/24$.

\emph{Case A: $\rho(a)>\varepsilon$ for some $a$ with $k\le a\le9k$.} There are $M\ge n/(24k)$ disjoint blocks of length $a+2k$ on the cycle. Take a prime $q>8n$. For a character $\chi$ of $\Z/q$ let $\Psi(\chi)$ be the mean over $B,C$ of $\abs{\E_I\,\chi(\mathrm{cnt}(BIC))}$. By the cuts, the number $S$ of ones satisfies $\abs{\E\,\chi(S)}\le\Psi(\chi)^M$. Let $D$ be the difference of two copies of $\mathrm{cnt}(BIC)$ with the same $B$ and $C$, and let $h=1-\operatorname{Re}\chi(D)$. Then $\Psi(\chi)^2\le1-\E\,h\le\exp(-\E\,h)$. The exponential function is convex, $D\ne0$ has probability $\rho=\rho(a)$, and multiplication by a fixed $D\ne0$ permutes the characters. Hence
\[\sum_\chi\Psi(\chi)^M\le\sum_{j=0}^{q-1}\exp\Bigl(-\frac{M\rho}{2}\Bigl(1-\cos\frac{2\pi j}{q}\Bigr)\Bigr)\le4\Bigl(2+\frac{q}{2\sqrt{M\rho}}\Bigr).\]
So every single value of $S$ has probability at most $3/\sqrt{M\rho}$, and $p\le3(2g+1)/\sqrt{M\varepsilon}$. With the lower bound on $p^3\eta n$ this gives the claim.

\emph{Case B: $\rho(a)\le\varepsilon$ for all $a$ with $k\le a\le9k$.} Then the count between two frames $B$ and $C$ is a function of $B$ and $C$, except with probability at most $\varepsilon$. Consider cycles with the word $B_0B_1B_2B_3I$, where $|B_i|=k$ and $|I|=y\le8k$. Cutting at $B_0$ and $B_2$ shows that the count is a function of $B_0$ and $B_2$, and cutting at $B_1$ and $B_3$ shows that it is a function of $B_1$ and $B_3$, each except with probability at most $2\varepsilon$. So it equals a constant $\kappa(y)$ except with probability at most $6\varepsilon$. One more letter between $B_1$ and $B_2$ changes the count by an amount that depends only on $B_1$, $B_2$ and the letter. Hence $\kappa(y+1)-\kappa(y)$ is the same integer $\lambda$ for all $y$. Let $\mu$ be the probability of label $1$. The mean count on a cycle of length $4k+y$ is $(4k+y)\mu$, and $y=0$ and $y=8k$ give $\abs{\lambda-\mu}\le12\varepsilon=p\eta/2$. So $\mu\le p\eta/2$ or $1-\mu\le p\eta/2$, and Markov's inequality gives $g\ge\eta n/2$.

Independent uniform identifiers from at least $n^2$ values are distinct with probability at least $1/2$, so the second part follows from the first with $p/2$ in place of $p$.

\section{Limits}

\begin{itemize}
\item The constants are not optimized, and $c$ depends on $d$ and $p$.
\item Theorems~\ref{thm:lower} and~\ref{thm:lean} need an identifier set of at least $n^2$ elements, or no identifiers.
\item Theorem~\ref{thm:upper} covers cycles and three colours. For tori of dimension at least $2$ only the lower bound is given.
\item For target densities $\alpha$ that tend to $0$ with $n$, no matching upper bound is given.
\end{itemize}

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content. Claude Opus 5.5 and Claude Opus 5.6 (Anthropic) were used throughout this research: to explore approaches, to develop and check proofs, to write the check scripts, and to draft the text.


\begin{thebibliography}{9}\small\raggedright

\bibitem{eq} A.~Nir, D.~Peleg. Distributed Near-Equitable Coloring in the LOCAL Model. \href{https://arxiv.org/abs/2609.26190}{arXiv:2609.26190}, 2026.

\bibitem{cv} R.~Cole, U.~Vishkin. Deterministic coin tossing with applications to optimal parallel list ranking. \emph{Information and Control} 70(1), 1986.

\bibitem{ring} M.~Naor. A lower bound on probabilistic algorithms for distributive ring coloring. \emph{SIAM Journal on Discrete Mathematics} 4(3), 1991.

\bibitem{rog} B.~A.~Rogozin. On the increase of dispersion of sums of independent random variables. \emph{Theory of Probability and Its Applications} 6(1), 1961.

\bibitem{mdep} S.~Janson. On degenerate sums of $m$-dependent variables. \href{https://arxiv.org/abs/1312.1563}{arXiv:1312.1563}, 2013.

\end{thebibliography}
\end{document}